\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{22cbc1bdf8955df60a6b8730beda9c2f5c7fcbdfb9ac306f23277e07ff50a74c}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\Sym}{\mathrm{Sym}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\res}{res}

\title{Subset and edge queries learn permutations avoiding forbidden positions}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Learning permutations avoiding forbidden positions}

\hypersetup{
  pdftitle={Subset and edge queries learn permutations avoiding forbidden positions},
  pdfauthor={Yifeng Li},
  pdfsubject={The least number of counterexamples with which subset queries learn every member of a nonempty support-closed set F of nonzero 0/1 vectors with pairwise incomparable supports, under a positivity condition on their span, is the dimension of the real span of F minus one. For the permutations of an n-element set with n>=1 avoiding a set H of forbidden positions, when some permutation avoids H, this is the span dimension of their permutation matrices minus one, and (n-1)\textasciicircum 2 when H is empty. With edge queries, when some permutation avoids H, every edge query tree that learns them all gives some permutation avoiding H at least C(n,2)-\#H answers no, (n(n-1)-\#H)/2 queries suffice, and we determine the exact number for label-preserving permutations. All statements are proved in Lean 4.},
  pdfkeywords={query learning, subset queries, counterexamples, edge queries, decision trees, permutation matrices, forbidden positions, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
The least number of counterexamples with which subset queries learn every member of a nonempty
support-closed set $F$ of nonzero $0/1$ vectors with pairwise incomparable supports, under a
positivity condition on their span, is the dimension of the real span of $F$ minus one. For the
permutations of an $n$-element set with $n\ge1$ avoiding a set $H$ of forbidden positions, when
some permutation avoids $H$, this is the span dimension of their permutation matrices minus one,
and $(n-1)^2$ when $H$ is empty. With edge queries, when some permutation avoids $H$, every edge
query tree that learns them all gives some permutation avoiding $H$ at least
$\binom n2-\card H$ answers no, $(n(n-1)-\card H)/2$ queries suffice, and we determine the
exact number for label-preserving permutations. All statements are proved in Lean~4.
\end{abstract}


This note registers the three theorems of batch \texttt{B0087} of \cite{clarelab2026math}. They
concern learning an unknown member of a set of $0/1$ vectors, in particular of permutation
matrices, with subset queries answered by counterexamples and with edge queries. Each theorem
below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

As in the Lean statements, the sets $W$, $A$, $I$ and $Y$ below lie in the universe
\texttt{Type} of Lean. For $z\in\R^A$ let $\supp z=\{j\in A : z_j\ne0\}$, and let $\spn$ denote
the real linear span.

\emph{Subset query trees.} Let $W$ be a set, $A$ a finite set and $v\colon W\to\R^A$. A subset
query tree over $(W,A)$ is either a leaf labelled by some $a\in W$ or a node labelled by some
$a\in W$ with a subtree $T_j$ for every $j\in A$. For $x\in W$ and $q\in\N$, a tree $T$
\emph{identifies $x$ within $q$ counterexamples} if $T$ is a leaf labelled by $x$; or $T$ is a
node labelled by $a$ and $q=0$ and $x=a$; or $T$ is a node labelled by $a$, $q\ge1$, and $T_j$
identifies $x$ within $q-1$ counterexamples for every $j\in A$ with $v(a)_j=1$ and $v(x)_j=0$.
Thus at a node labelled by $a$ the learner proposes $a$, and unless $x=a$ it receives an arbitrary
counterexample $j\in\supp v(a)\setminus\supp v(x)$. For a finite set $F\subseteq W$, \emph{$q$
counterexamples suffice for $F$} if some subset query tree identifies every $x\in F$ within $q$
counterexamples. The set $F$ is \emph{support-closed} if every $a\in W$ with
$\supp v(a)\subseteq\bigcup_{w\in F}\supp v(w)$ lies in $F$.

\begin{theorem}[Subset queries learn a support-closed set of nonzero $0/1$ vectors with the span dimension minus one counterexamples]\label{thm:subset}
Let $W$ be a set, $A$ a finite set and $v\colon W\to\R^A$ with $v(w)_j\in\{0,1\}$ for all $w$
and $j$, such that
\begin{enumerate}
\item[(i)] $v(w)\ne0$ for every $w\in W$;
\item[(ii)] for all $a\ne b$ in $W$ there is $j\in A$ with $v(a)_j=1$ and $v(b)_j=0$;
\item[(iii)] every $z\in\spn v(W)$ with $z_j\ge0$ for all $j$ lies in
  $\spn\{v(w) : w\in W,\ \supp v(w)\subseteq\supp z\}$.
\end{enumerate}
Then for every nonempty finite support-closed set $F\subseteq W$, the least $q\in\N$ such that
$q$ counterexamples suffice for $F$ is $\dim\spn v(F)-1$.
\end{theorem}

\emph{Permutations.} For a finite set $I$ let $\Sym(I)$ be the set of permutations of $I$. For
$p\in\Sym(I)$ let $v(p)\in\R^{I\times I}$ be its permutation matrix, $v(p)_{(i,j)}=1$ if
$p(i)=j$ and $v(p)_{(i,j)}=0$ otherwise. A permutation $p$ \emph{avoids} $H\subseteq I\times I$ if
$(i,p(i))\notin H$ for every $i\in I$, and $P_H$ is the set of permutations of $I$ that avoid $H$.
With $W=\Sym(I)$, $A=I\times I$ and this $v$, a counterexample to a proposal $g\ne x$ is a position
$(i,g(i))$ with $x(i)\ne g(i)$.

\begin{theorem}[Subset queries learn a permutation avoiding forbidden positions with the span dimension of the permutation matrices avoiding them minus one counterexamples]\label{thm:perm}
Let $I$ be a nonempty finite set with $n$ elements, and use subset query trees over
$(\Sym(I),I\times I)$ with $v$ as above.
\begin{enumerate}
\item For every $H\subseteq I\times I$ with $P_H\ne\emptyset$, the least $q\in\N$ such that $q$
  counterexamples suffice for $P_H$ is $\dim\spn v(P_H)-1$.
\item The least $q\in\N$ such that $q$ counterexamples suffice for $\Sym(I)$ is $(n-1)^2$.
\end{enumerate}
\end{theorem}

\emph{Edge query trees.} Let $I$ be a finite set with $n$ elements. An edge query tree over $I$
is either a leaf labelled by a permutation of $I$ or a node labelled by a pair $(i,j)\in I\times
I$ with two subtrees $T_{\mathrm{yes}}$ and $T_{\mathrm{no}}$. The run of $p\in\Sym(I)$ starts
at the root and at a node labelled by $(i,j)$ continues in $T_{\mathrm{yes}}$ if $p(i)=j$ and in
$T_{\mathrm{no}}$ otherwise, until it reaches a leaf. We write $\res_T(p)$ for the label of that
leaf, $Q_T(p)$ for the number of nodes on the run and $N_T(p)$ for the number of those nodes at
which the run continues in $T_{\mathrm{no}}$.

\begin{theorem}[Edge queries learn a permutation avoiding forbidden positions]\label{thm:edge}
Let $I$ be a finite set with $n$ elements.
\begin{enumerate}
\item For every $H\subseteq I\times I$ with $P_H\ne\emptyset$ and every edge query tree $T$ over
  $I$ with $\res_T(p)=p$ for all $p\in P_H$, some $p\in P_H$ satisfies
  $\binom n2\le\card H+N_T(p)$.
\item For every set $C\subseteq\Sym(I)$, with $E$ the number of pairs $(i,j)\in I\times I$ such that
  $p(i)=j$ for some $p\in C$, some edge query tree $T$ over $I$ satisfies $\res_T(p)=p$ and
  $2Q_T(p)+n\le E$ for every $p\in C$.
\item For every $H\subseteq I\times I$, some edge query tree $T$ over $I$ satisfies $\res_T(p)=p$
  and $2Q_T(p)+\card H\le n(n-1)$ for every $p\in P_H$.
\item For every finite set $Y$, every map $\lambda\colon I\to Y$ and every $q\in\N$, with
  $m_y=\card{\lambda^{-1}(y)}$ for $y\in Y$: some edge query tree $T$ over $I$ satisfies
  $\res_T(p)=p$ and $Q_T(p)\le q$ for every $p\in\Sym(I)$ with $\lambda(p(i))=\lambda(i)$ for all
  $i\in I$ if and only if $\sum_{y\in Y}\binom{m_y}2\le q$.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:subset,thm:perm}.} New are the exact number of counterexamples for support-closed
sets under the conditions (i) to (iii), its value for the permutations that avoid a set of
forbidden positions, and the value $(n-1)^2$ for all permutations of an $n$-element set.

\emph{\Cref{thm:edge}.} For the set of all $n\times n$ permutation matrices,
\cite[Theorem~1.1, p.~3]{MSZMatchings} states that the deterministic query complexity of learning a
hidden member with edge queries, counting every query on a worst-case input, is $n(n-1)/2$. New are
the forbidden positions in (a) and (c), the upper bound (b) for every set of permutations in terms
of the positions its members use, and the exact number (d) for the permutations that preserve a
labelling.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0087} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0087}{\texttt{\rev}}, the commit at which
the batch was last changed. The file \path{batches/B0087/B0087/Statements/Main.lean} defines
subset query trees as \texttt{B0087.SubsetQueryTree} with identification as
\texttt{B0087.SubsetQueryTree.Identifies}, the sufficiency of $q$ counterexamples, $\dim\spn v(F)$
and support-closed sets as \texttt{B0087.CounterexamplesSuffice}, \texttt{B0087.spanFinrank} and
\texttt{B0087.SupportClosed}, the permutation matrix $v(p)$, avoidance, $P_H$ and the positions used
by a set of permutations as \texttt{B0087.permVector}, \texttt{B0087.Avoids},
\texttt{B0087.avoiding} and \texttt{B0087.usedPositions}, edge query trees as
\texttt{B0087.QueryTree} with $\res_T$, $Q_T$ and $N_T$ as \texttt{result}, \texttt{queries} and
\texttt{negatives}, and the statements of \cref{thm:subset,thm:perm,thm:edge} as the propositions
\texttt{B0087.Statements.SubsetQueriesOnClosedSets},
\texttt{B0087.Statements.SubsetQueriesWithForbiddenPositions} and
\texttt{B0087.Statements.EdgeQueriesWithForbiddenPositions}. The file
\path{batches/B0087/B0087/Verify.lean} proves them as the theorems \texttt{B0087.R0197},
\texttt{B0087.R0198} and \texttt{B0087.R0199} and prints their axioms; each of the three depends
on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. The batch
is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}